\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,longtable,array}
\usepackage[authoryear,round]{natbib}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{xurl}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\gp}{\mathfrak p}
\newcommand{\gs}{\mathfrak s}
\newcommand{\gell}{\mathfrak e}
\newcommand{\gu}{\mathfrak u}
\newcommand{\grt}{\mathfrak{grt}_1}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\SL}{\operatorname{SL}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Arithmetic classes exhaust the normalizer quotients of spherical point pushing through degree six and of the elliptic geometric Lie algebra through degree twelve}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\hypersetup{pdftitle={Arithmetic classes exhaust the normalizer quotients of spherical point pushing through degree six and of the elliptic geometric Lie algebra through degree twelve},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\begin{document}
\maketitle
\begin{abstract}
Let \(\gs_3\) be the positive special outer derivation algebra of the free
Lie algebra on three generators, and let \(\gp\subset\gs_3\) be its
point-pushing subalgebra, the outer image of the infinitesimal pure braid
Lie algebra \(\mathfrak t_3\) acting on the free fibre of
\(\mathfrak t_4\to\mathfrak t_3\). The infinitesimal configuration action
gives an injective graded Lie map from Drinfeld's
Grothendieck--Teichm\"uller Lie algebra \(\grt\) to
\(N_{\gs_3}(\gp)/\gp\), and this map is an isomorphism through degree six:
the quotient has dimension one in degrees three and five and is zero in the
other degrees up to six. For the free Lie algebra on two generators, let
\(\mathfrak g=\mathfrak{sl}_2\ltimes\gu\) be Hain and Matsumoto's geometric
elliptic image in the outer derivations that preserve the boundary class.
Modulo \(\gu\), the positive part of the normalizer of \(\mathfrak g\) has
dimension one in degrees six and ten, and it is zero in every other degree
up to twelve and in every odd degree. Once a rational fibre functor and
compatible splittings are fixed, the mixed Tate Lie algebra identifies it
with \(\grt\) through degree twelve, degrees doubled. The kernel of filling
one puncture, \(\gs_3\to\gs_2\), needs \(2,0,3,0,13,0\) minimal generators
in degrees one to six as a Lie ideal of \(\gs_3\). We prove the upper
bounds by exact rational rank computations; the lower bounds are the
arithmetic classes of Brown, of Hain and Matsumoto, and of Dorigoni et al.
\end{abstract}

\section{Finite normalizer exhaustion}

The arithmetic classes in degrees three and five account for every
spherical point-pushing normalizer class through degree six. Their elliptic
counterparts account for every class normalizing the full geometric relative
Lie algebra through ordinary degree twelve. The word ``full'' in the latter
statement includes the degree-zero \(\mathfrak{sl}_2\)-action and every
positive geometric generator.

More precisely, let \(\gs_3\) be the positive special outer derivation
algebra of the free Lie algebra on \(x,y,z\), with fourth peripheral
direction \(-x-y-z\). Let \(\gp\) be the free point-pushing subalgebra
generated by
\[
 u=([y,x],[x,y],0),\qquad v=([z,x],0,[x,z]).
\]
Proposition~\ref{prop-perv2-spherical-grt-comparison} identifies
\(N_{\gs_3}(\gp)/\gp\) with \(\grt\) through degree six.
For the free Lie algebra on \(a,b\), let \(\gell\) be its positive outer
boundary derivation algebra, and let
\(\mathfrak g=\mathfrak{sl}_2\ltimes\gu\) be the full geometric relative
image. Theorem~\ref{thm-perv2-elliptic-normalizer} determines
\(N^+_{\gell}(\mathfrak g)/\gu\) through degree twelve and identifies it
with the same arithmetic truncation, after doubling degrees.

The decisive elliptic step is an upper bound. Degree-zero symmetry leaves
three invariant candidates in degree ten. Their brackets with
\(\epsilon_4\), reduced modulo the geometric degree-fourteen space, have
rank two. The explicit matrix in
Appendix~\ref{sec-perv2-finite-certificates} exhibits that obstruction.
The known arithmetic class supplies the remaining line and normalizes
every geometric degree. On the spherical side, testing brackets with the
two free point-pushing generators gives the complete normalizer condition.

Filling \(x\) defines an ideal
\(\mathfrak k=\ker(\gs_3\to\gs_2)\).
Proposition~\ref{prop-perv2-spherical-finite-normalizer} also gives
\[
 \dim\bigl(\mathfrak k/[\gs_{3,+},\mathfrak k]\bigr)_n
 =2,0,3,0,13,0\qquad(1\le n\le6).
\]
Thus the two point-pushing directions and the first three additional
generators do not generate this ambient ideal: thirteen more generators
are needed in degree five. We give a short explicit witness that point
pushing itself is not an ideal.

\subsection*{Inputs and nearby characterizations}

The arithmetic inclusions are established inputs. Drinfeld's coherent
chord action and Ihara's special outer derivations supply the spherical
framework \cite[\S5, pp.~851--853; \S6, p.~856]{Drinfeld1991}
\cite[\S1.2, pp.~137--138]{Ihara1992}.
Brown's faithful mixed-Tate action supplies the nonzero odd arithmetic
generators \cite[Theorem~1.1 and \S1.1, arXiv pp.~1--3]{Brown2012}.
Hain--Matsumoto determine the geometric elliptic image and its arithmetic
extension \citep[Theorem~10.7, Corollary~23.3 and Remark~29.3]{HainMatsumoto2020}.
Dorigoni, Doroudiani, Drewitt, Hidding, Kleinschmidt,
Schlotterer, Schneps and Verbeek construct the homogeneous arithmetic
representatives used below \citep[Theorem~5.4.1 and Proposition~6.3.3]{Dorigoni2026}.
The results here give finite upper bounds
matching those inclusions. Darn\'e's classical tangential rank formula
and the standard Lyndon basis are credited where they enter the proofs.

Enriquez and Furusho characterize membership in \(\grt\) by the existence
of a compatible derivation for two strand maps
\cite[Theorem~13, pp.~8--11]{EnriquezFurusho2026}.
Their criterion starts with an element \(C\) of their inertia-preserving
subalgebra and its associated derivation \(D_C\) of \(\mathfrak t_3\).
One derivation of \(\mathfrak t_4\) must intertwine \(D_C\) along both
\(\mu_{123},\mu_{124}:\mathfrak t_3\to\mathfrak t_4\), with an inner
correction allowed for the second map. Here the defining test is
\([D,u],[D,v]\in\gp\) for one point-pushing image in the special outer
derivations of a free fibre. An equivalence between these conditions is
not proved here; the finite spherical statement is obtained directly
from its own complete normalizer matrices.

\subsection*{Proof organization and certificates}

Section~\ref{sec-lie-conventions} fixes the grading and elementary
normalizations. Section~\ref{sec-perv2-spherical-calculations} proves
the rational filling statements, computes the two spherical matrices,
and compares the normalizer quotient with the arithmetic action.
Section~\ref{sec-perv2-elliptic-calculations} first constructs the entire
geometric piece recursively, then combines symmetry, the positive
obstruction and the arithmetic lower bounds.
Appendix~\ref{sec-perv2-finite-certificates} gives the precise basis order,
the elimination and rank proofs, and the explicit degree-ten elliptic
obstruction certificate. Only exact integers and rational numbers are used.

\section{Conventions and elementary Lie facts}
\label{sec-lie-conventions}

All Lie algebras in the main calculations are over \(\Q\), and are graded
by ordinary bracket length. A derivation has degree \(n\) when it raises
bracket length by \(n\). Put
\[
 L_r=L_\Q(X_1,\ldots,X_r),\qquad
 \ell_n(r)=\dim L_{r,n}=\frac1n\sum_{d\mid n}\mu(d)r^{n/d}.
\]
An inner derivation is \(\ad(c):x\mapsto[c,x]\). A special derivation
satisfies
\[
 D(X_i)=[a_i,X_i],\qquad D(S)=[a_0,S],\qquad S=\sum_iX_i.
\]
The positive quotient by inner derivations is denoted \(\gs_r\).
Subtracting \(\ad(a_0)\) gives a representative killing \(S\).

\begin{lemma}\label{lem-perv2-integral-bracket-spanning}
For a free Lie algebra over \(\Z\), \(\Z_p\) or \(\Q\), and \(m\ge2\),
\[
 L_m=\sum_i[L_{m-1},X_i].
\]
Over \(\Q\) or \(\Z_p\), the centralizer of a primitive degree-one
generator in the free Lie algebra is its scalar span.
\end{lemma}
The integral facts are recalled in Darn\'e's rank calculation
\cite[Appendix~A, p.~216]{Darne2025}.
\begin{proof}
The identity
\([u,[v,w]]=[[u,v],w]-[[u,w],v]\)
expresses every Lie monomial as an integral sum of left-normed monomials;
each ends in a generator. For the centralizer assertion, make an invertible
linear change of generators so that the primitive vector is \(X_1\).
In the tensor algebra a homogeneous polynomial commuting with \(X_1\)
has least word a power of \(X_1\); subtracting that power and repeating
shows it lies in the polynomial algebra on \(X_1\).
A Lie element is primitive for the tensor coproduct, and in these
characteristic-zero coefficient rings only the degree-one powers are
primitive. This proves the assertion.
\end{proof}

\section{Spherical filling and the point-pushing normalizer}
\label{sec-perv2-spherical-calculations}

For the algebraic integral versions, use $\Z_p$ and the same ordinary grading.
The rank calculation for sum-preserving tangential derivations is
classical; we use \citet[Appendix~A, equation~(A.3), p.~216]{Darne2025}.
His Propositions~A.1--A.3 also compare the braid subalgebra with this
larger algebra. The outer quotient and the $S_3$ character needed
for filling are specified below.

\begin{proposition}\label{prop-perv2-special-dimensions}
For $r\ge2$,
\[
 \dim\gs_{r,1}=\frac{(r+1)(r-2)}2,\qquad
 \dim\gs_{r,n}=r\ell_n(r)-\ell_{n+1}(r)\quad(n\ge2).
\]
The corresponding integral module is free over $\Z_p$.
If $V$ is the standard two-dimensional representation of $S_3$, then
\begin{equation}\label{eq-perv2-tripod-character}
 [\gs_{2,n}]=[V\otimes L_n(V)]-[L_{n+1}(V)]\qquad(n\ge2).
\end{equation}
The multiplicities of its trivial, sign and standard constituents are
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 \mathbf1&0&0&1&0&1&0&2&1&4&2&9&7\\
 \mathrm{sgn}&0&0&0&0&0&0&0&1&1&2&4&7\\
 V&0&0&0&0&1&0&2&1&4&4&12&13
\end{array}
\]
\end{proposition}
\begin{proof}
Subtracting $\ad(a_0)$ gives a representative killing $S=\sum_iX_i$.
In degree at least two it is unique: a homogeneous element of that
degree centralizing the primitive vector $S$ is zero. Consequently
the rank in degree at least two is exactly the classical
sum-preserving tangential rank in \citet[(A.3), p.~216]{Darne2025}.
In degree one that source gives rank $r(r-1)/2$, and the outer
quotient removes the single inner direction $\ad(S)$.
In the symmetric pair-coordinate basis of that space this direction
is the all-ones vector, hence primitive. This gives the stated
rank and a free integral quotient. In higher degrees the unique
sum-preserving representatives form a kernel in $L_n^{\oplus r}$,
which is free over $\Z_p$.

For the tripod use $X,Y,-X-Y$, permuted by $S_3$. Record their three
degree-$n$ conjugators and quotient by simultaneous addition of an
inner conjugator. The permutation module modulo its diagonal is $V$.
For $n\ge2$, each conjugator is unique because its generator has no
degree-$n$ centralizer. The boundary map sends the three conjugators
to the sum of their brackets with $X,Y,-X-Y$. It kills the diagonal,
and it is onto by Lemma~\ref{lem-perv2-integral-bracket-spanning}.
It therefore gives the equivariant exact sequence
\[
 0\longrightarrow\gs_{2,n}\longrightarrow
 V\otimes L_n(V)\longrightarrow L_{n+1}(V)\longrightarrow0.
\]
To evaluate its character, use the Witt identity
\[
 t_n(g):=\operatorname{tr}(g\mid L_n(V))
 =\frac1n\sum_{d\mid n}\mu(d)\operatorname{tr}(g^d\mid V)^{n/d}.
\]
This trace form follows directly from the
Poincar\'e--Birkhoff--Witt theorem and the tensor-algebra description
of the enveloping algebra \cite[\S1, (1.6)--(1.7)]{LalondeRam1995}.
If the eigenvalues of $g$ on $L_j(V)$ are $\lambda_{j,k}$, their
graded character identity is
\[
 \frac{1}{1-\operatorname{tr}(g\mid V)t}
 =\prod_{j,k}(1-\lambda_{j,k}t^j)^{-1}.
\]
Taking logarithms, comparing the coefficient of $t^n$, and applying
M\"obius inversion gives the displayed formula.
The traces on $V$ at the identity, transposition and three-cycle are
$2,0,-1$. If $c_1,c_2,c_3$ are the resulting characters of $\gs_{2,n}$,
the three multiplicities are respectively
\[
 \frac{c_1+3c_2+2c_3}{6},\qquad
 \frac{c_1-3c_2+2c_3}{6},\qquad
 \frac{c_1-c_3}{3}.
\]
Substitution proves every table entry. Degree one was computed separately.
\end{proof}

\begin{proposition}\label{prop-perv2-filling-strictness}
Killing $x$ gives a split graded Lie surjection $\gs_3\to\gs_2$.
Put $\mathfrak k=\ker(\gs_3\to\gs_2)$. The point-pushing algebra
$\gp$ is the free Lie algebra on
\[
 u=([y,x],[x,y],0),\qquad v=([z,x],0,[x,z]).
\]
There is a based graded filling map $T:\gs_3\to\Der L(y,z)$ whose
restriction to $\gp$ is an isomorphism onto $\ad L(y,z)$.
The dimensions in degrees one through six are
\[
\begin{array}{c|rrrrrr}
 n&1&2&3&4&5&6\\\hline
 \gs_{3,n}&2&1&6&6&28&36\\
 \gs_{2,n}&0&0&1&0&3&0\\
 \mathfrak k_n&2&1&5&6&25&36\\
 \gp_n&2&1&2&3&6&9\\
 (\ker T)_n&0&0&3&3&19&27
\end{array}
\]
\end{proposition}
\begin{proof}
A special derivation on $y,z$ in degree at least two has a unique
representative killing $y+z$. Extend it by $D(x)=0$. This gives a
special derivation killing $x+y+z$, and extension commutes with
brackets. The degree-one target is zero, proving the splitting.

For a sum-preserving representative with $D(x)=[a_x,x]$, put
\begin{equation}\label{eq-perv2-based-graded-filling}
 T(D)=\overline D-\ad(\overline{a_x})\quad\text{on }L(y,z),
\end{equation}
where bars kill $x$. Subtracting $\ad(a_x)$ makes the representative
fix $x$, so it descends to this derivation. An inner change adds the
same term to the two summands. The ambiguity in $a_x$ is a scalar
multiple of $x$ in degree one and zero otherwise, so it disappears
under filling. The bracket of two representatives fixing $x$ again
fixes $x$ and descends to the bracket of their induced derivations.
Any change of such a representative by an inner derivation fixing
$x$ also vanishes after filling. Thus $T$ is a well-defined Lie map.

Direct substitution gives
\[
 T(u)=-\ad(y),\qquad T(v)=-\ad(z).
\]
The free Lie algebra on $y,z$ has zero centre, since an element
commuting with both generators belongs to both scalar lines.
Consequently the Lie algebra generated by $u,v$ is free and maps
isomorphically to $\ad L(y,z)$.

In degree one the sum-preserving tangential representatives are
spanned by $u,v,w=(0,[z,y],[y,z])$, with sole inner relation
$u+v+w=\ad(x+y+z)$. Thus $\gs_{3,1}=\gp_1$ and the based kernel
has zero degree-one part. For $n\ge2$, a normalized derivation
with zero filled outer class fills to $\ad(c)$ and kills $y+z$.
The centralizer lemma forces $c=0$. Hence the filling-kernel matrix
can test actual zero after filling, without a further inner quotient.

The kernel of $T$ is contained in $\mathfrak k$, and $T$ maps
$\mathfrak k$ onto $\ad L(y,z)$ because it already does so on $\gp$.
Therefore
\[
 \dim\mathfrak k_n=\dim\gs_{3,n}-\dim\gs_{2,n},\qquad
 \dim(\ker T)_n=\dim\mathfrak k_n-\ell_n(2).
\]
The preceding dimension formula gives every entry of the table.
\end{proof}

\begin{corollary}\label{cor-perv2-pointpush-not-ideal}
The point-pushing algebra $\gp$ is not an ideal in $\gs_3$.
\end{corollary}
\begin{proof}
Set
\[
 E(x)=[[y,[x,y]],x],\qquad E(y)=-[[x,[x,y]],y],\qquad E(z)=0.
\]
Jacobi gives $E(x)+E(y)=0$, so $E$ is special. Its conjugator at
$x$ and all its values vanish after killing $x$, hence $T(E)=0$.
In the tensor algebra,
\[
 E(x)=xxyy-2xyxy+2yxyx-yyxx.
\]
The $z$-value of $[E,v]$ is $[E(x),z]$, whose coefficient at
$xxyyz$ is one. Thus $[E,v]\ne0$. But
$T([E,v])=[T(E),T(v)]=0$, whereas $T$ is injective on $\gp$.
It follows that $[E,v]\notin\gp$.
\end{proof}

\subsection{Finite normalizer and ideal calculations}

The matrices below have rational entries determined by bracket
expansion. Order the alphabet $x<y<z$, or $a<b$. A word $w$ is
Lyndon if it is lexicographically smaller than every proper nonempty
suffix. For a letter put $b(w)=w$. For a longer Lyndon word let $v$
be its longest proper Lyndon suffix, write $w=uv$, and set
$b(w)=[b(u),b(v)]$. These brackets form an integral basis, and the
least associative word in $b(w)$ is $w$, with coefficient one
\cite[\S1, (1.1)--(1.3)]{LalondeRam1995}.
Thus Lie coordinates are found successively by subtracting the
least word coefficient times its corresponding $b(w)$.

Write a derivation as the tuple of its generator values. Its bracket
is determined by
\begin{equation}\label{eq-perv2-derivation-bracket-rule}
 [D,E](X_i)=D(E(X_i))-E(D(X_i)),\qquad D(uv)=D(u)v+uD(v).
\end{equation}
For an independent column matrix $C$, eliminate its columns from left
to right, each time choosing the least nonzero residual coordinate.
Let $I$ be the resulting insertion-ordered pivot coordinates. Then
\begin{equation}\label{eq-perv2-column-residual}
 R_C(v)=v-C(C_I)^{-1}v_I
\end{equation}
vanishes exactly when $v$ belongs to the column span of $C$.

\begin{proposition}\label{prop-perv2-spherical-finite-normalizer}
Through degree six the point-pushing normalizer and the minimal
generators of the filling kernel as an ambient Lie ideal have dimensions
\[
\begin{array}{c|rrrrrr}
 n&1&2&3&4&5&6\\\hline
 N_{\gs_3}(\gp)_n&2&1&3&3&7&9\\
 (N_{\gs_3}(\gp)/\gp)_n&0&0&1&0&1&0\\
 {}[\gs_{3,+},\mathfrak k]_n&0&1&2&6&12&36\\
 (\mathfrak k/[\gs_{3,+},\mathfrak k])_n&2&0&3&0&13&0
\end{array}
\]
\end{proposition}
\begin{proof}
Take the kernel of the bracket matrix
$(a_x,a_y,a_z)\mapsto[a_x,x]+[a_y,y]+[a_z,z]$ to form a basis
$S_n$ of sum-preserving derivations. In degree one discard the
own-generator zero directions and the one inner direction;
in higher degrees there is no further quotient.
Evaluating Lyndon brackets on $u,v$ gives an independent column
matrix $P_n$ for $\gp_n$ by Proposition~\ref{prop-perv2-filling-strictness}.
For each column $D$ of $S_n$ form
\[
 B_n(D)=\bigl(R_{P_{n+1}}([D,u]),R_{P_{n+1}}([D,v])\bigr).
\]
The kernel is exactly the normalizer: the two conditions are
necessary, and the derivation rule extends them from $u,v$ to all
their Lie words. Exact elimination gives
\[
 \operatorname{rank}B_n=0,0,3,3,21,27\quad(1\le n\le6).
\]
Subtracting these ranks from $\dim S_n$ gives the first two rows.

To compute the ideal quotient, set $x=0$ in $S_n$ and take the
kernel, obtaining a basis $K_n$ of $\mathfrak k_n$. In degree one
the outer target is zero; in higher degrees the normalization
makes zero outer image equivalent to zero image.
Form the matrix with columns
\[
 [D,E],\qquad D\in S_i,\quad E\in K_{n-i},\quad1\le i<n.
\]
Its ranks are $0,1,2,6,12,36$, giving the third row, and subtraction
from $\dim\mathfrak k_n$ gives the fourth. The elimination
certificates and complete recurrence for these matrices are in
Appendix~\ref{sec-perv2-finite-certificates}.
The quotient by $[\gs_{3,+},\mathfrak k]$ records minimal homogeneous
generators: induction on degree expresses every kernel element
using chosen lifts of a quotient basis and lower-degree brackets,
while any generating family must span the quotient.
\end{proof}

We use Drinfeld's positive graded Grothendieck--Teichm\"uller Lie
algebra $\grt$ over $\Q$: its homogeneous elements are Lie polynomials
in two variables satisfying antisymmetry, the infinitesimal
three-cycle relation and the infinitesimal pentagon, with the
Ihara bracket \cite[\S5, equations~(5.17)--(5.21), p.~851]{Drinfeld1991}.

\begin{proposition}\label{prop-perv2-spherical-grt-comparison}
The infinitesimal configuration action defines an injective graded Lie map
\[
 \grt\longrightarrow N_{\gs_3}(\gp)/\gp.
\]
It is an isomorphism through degree six, including all brackets
whose total degree is at most six.
\end{proposition}
\begin{proof}
We first identify point pushing as the outer action of the three-strand
base on a free configuration fibre. The coherent chord action then gives
a normalizing class. Filling detects its injectivity, and the two finite
upper bounds, together with Brown's classes, finish the comparison.

Write $\mathfrak t_m$ for the Lie algebra of infinitesimal pure braids
\citep{Kohno1985,Drinfeld1991}, on generators $t_{ij}=t_{ji}$ with
\[
 [t_{ij},t_{kl}]=0\quad(i,j,k,l\text{ distinct}),\qquad
 [t_{ij},t_{ik}+t_{jk}]=0.
\]
In $\mathfrak t_3$, $c=t_{12}+t_{13}+t_{23}$ is central.
Substituting $t_{23}=c-t_{12}-t_{13}$ shows directly that
$\mathfrak t_3=L(t_{12},t_{13})\oplus\Q c$.
Set $x=t_{14}$, $y=t_{24}$ and $z=t_{34}$. Forgetting the fourth
strand gives
\[
 0\longrightarrow L(x,y,z)\longrightarrow\mathfrak t_4
 \longrightarrow\mathfrak t_3\longrightarrow0.
\]
To verify this sequence from the presentation, let $t_{ij}$ act on
the free Lie algebra on $x_1=x,x_2=y,x_3=z$ by
\[
 \rho(t_{ij})(x_i)=[x_i,x_j],\qquad
 \rho(t_{ij})(x_j)=[x_j,x_i],\qquad
 \rho(t_{ij})(x_k)=0\quad(k\ne i,j).
\]
These derivations kill $S=x+y+z$, and their sum is $-\ad S$.
The Jacobi identity verifies the $\mathfrak t_3$ relations.
The semidirect product so defined satisfies every relation for
$\mathfrak t_4$, and the two maps on the named generators are inverse.
This proves the sequence and the freeness of its kernel.
In outer special derivations,
$\rho(t_{12})=-u$, $\rho(t_{13})=-v$, and $\rho(c)$ is inner.
Thus the outer image is precisely $\gp$.

For $\psi\in\grt$, the infinitesimal parenthesized chord action fixes
elementary two-strand chords and changes an associativity map on
three blocks by $1+\varepsilon\psi(t_{AB},t_{BC})$, where
$\varepsilon^2=0$. Drinfeld's antisymmetry, three-term and pentagon
equations give its coherence; Proposition~5.7 gives the special
identity, and equation~(5.21) gives the Ihara bracket
\cite[\S5, equations~(5.17)--(5.21), p.~851; Proposition~5.7, p.~853]{Drinfeld1991}.
Deletion substitutes zero for a deleted chord, and cabling substitutes
the corresponding sum. Both operations commute with evaluating
$\psi$. If a block is empty, the correction is
$\psi(T,0)=\psi(0,T)=0$, since the relevant degree exceeds one.
The action therefore preserves the displayed extension.

Let $D_\psi$ be its fibre derivation. Bringing $t_{i4}$ to an elementary
two-strand chord by a change of parenthesization shows that
$D_\psi(x_i)=[A_i,x_i]$. Cabling the first three strands gives
$D_\psi(S)=[A_0,S]$. Its outer class belongs to $\gs_3$.
If $\delta_\psi$ is the quotient derivation and $T$ lies in the
chosen copy of $\mathfrak t_3$, its derivative differs from a lift
of $\delta_\psi(T)$ by $C_T\in L_3$. The derivation identity gives
\[
 [D_\psi,\rho(T)]
 =\rho(\delta_\psi(T))+\ad(C_T).
\]
Modulo inner derivations this lies in $\gp$. Thus $D_\psi$
normalizes the entire point-pushing algebra.
Changing a base parenthesization changes the derivation by an inner
derivation of $\mathfrak t_4$. Its fibre component is inner on $L_3$,
and its quotient component acts through $\gp$. Consequently the
class modulo $\gp$ is independent of this choice. Differentiating
composition shows that the resulting map respects the Ihara bracket.

Filling $x$ is deletion of the corresponding strand. Its induced
tripod derivation is, with compatible ordered labels,
\[
 d_\psi(y)=0,\qquad d_\psi(z)=[\psi(y,z),z],
\]
the faithful special action of \citet[\S6, p.~856]{Drinfeld1991}.
Here is the faithfulness argument. In homogeneous degree $n>1$,
if $d_\psi=\ad A$, then $[A,y]=0$. The centralizer of $y$ in
the free Lie algebra is $\Q y$, whose degree-$n$ part is zero.
Thus $A=0$, and $[\psi(y,z),z]=0$ similarly forces $\psi=0$.
There is no degree-one exception: antisymmetry makes a candidate
a multiple of $y-z$, and substituting zero for every chord except
$t_{12}$ in the pentagon forces that multiple to vanish.
Both $u$ and $v$ have zero filled outer action. If the class of
$D_\psi$ were in $\gp$, the filled tripod class would therefore
vanish, forcing $\psi=0$. This proves injectivity.

The normalizer quotient dimensions in degrees one through six are
$0,0,1,0,1,0$. Brown's faithful mixed-Tate action supplies nonzero
classes in $\grt$ in degrees three and five
\cite[Theorem~1.1 and \S1.1, arXiv pp.~1--3]{Brown2012}. Their injective images span
the two one-dimensional target pieces; every other target piece
in this range is zero. This proves equality through degree six.
Since the map is a Lie map, the equality includes all brackets
whose total degree lies in that range.
\end{proof}

\section{The elliptic geometric image and its normalizer}
\label{sec-perv2-elliptic-calculations}

Put $H=\Q a\oplus\Q b$, $L=L(H)$ and $\omega=[a,b]$. Let $\gell_n$
be the degree-$n$ derivations killing $\omega$, modulo the inner
derivations that kill $\omega$. This is equivalently the outer algebra
preserving the boundary conjugacy class. All degrees below are ordinary
derivation degrees. For Hain--Matsumoto's filtration $W$ \citep{HainMatsumoto2020}, degree $n$
corresponds to $W$-degree $-n$; their relative filtration $M$ is different.

\begin{proposition}\label{prop-perv2-elliptic-character}
For positive degrees,
\[
 [\gell_n]=[H\otimes L_{n+1}(H)]-[L_{n+2}(H)]-\delta_{n,2}[\Q],
\]
and hence
\[
 \dim\gell_n=2\ell_{n+1}(2)-\ell_{n+2}(2)-\delta_{n,2}.
\]
\end{proposition}
\begin{proof}
A derivation is specified by $D(a),D(b)\in L_{n+1}$. Killing $\omega$
is the kernel equation for the surjection
\[
 L_{n+1}^{\oplus2}\longrightarrow L_{n+2},\qquad
 (A,B)\longmapsto[A,b]+[a,B].
\]
Surjectivity is Lemma~\ref{lem-perv2-integral-bracket-spanning}.
The symplectic identification $H^*\simeq H$ makes this map
$\SL_2$-equivariant, giving the first two character terms.

The centralizer of $\omega$ in the free Lie algebra is $\Q\omega$.
Here is a direct proof in the tensor algebra. Order $a<b$.
If a nonzero homogeneous tensor $P$ commutes with $ab-ba$ and
has least word $v$, comparison of least words gives
$vab=abv$. Since $ab$ is a primitive word, $v=(ab)^m$.
Subtract the matching multiple of $(ab-ba)^m$ from $P$.
Any nonzero remainder still commutes and would again have least
word $(ab)^m$, although that coefficient has been removed.
Hence $P$ is a multiple of $(ab-ba)^m$.
If $P$ is a Lie element it is primitive for the tensor coproduct.
For $m>1$, the binomial coproduct of $\omega^m$ has nonzero
mixed terms over $\Q$. Thus $m=1$. Consequently the inner
boundary derivations remove exactly one trivial representation
in degree two, the inner-boundary line identified by Hain--Matsumoto
\cite[Remark~22.2, p.~64]{HainMatsumoto2020}.
Taking dimensions proves the formula.
\end{proof}

\subsection{The geometric generators}
Set $B_j=\ad_a^j(b)$. For every even $k\ge4$ define
\begin{align}
 \epsilon_k(a)&=-B_k,\nonumber\\
 \epsilon_k(b)&=[B_{k-1},b]
 -\sum_{\substack{j+h=k-1\\j>h>0}}(-1)^j[B_j,B_h].
 \label{eq-perv2-epsilon-generators}
\end{align}
Let $\gu$ be generated by their full $\mathfrak{sl}_2$-orbits,
and put $\mathfrak g=\mathfrak{sl}_2\ltimes\gu$.
The algebra $\gu$ is the positive-degree part of the outer image,
and $\mathfrak g$ is the full image of the geometric relative completion
of $\SL_2(\Z)$, by \citet[Theorem~10.7, pp.~36--37; Proposition~20.1 and Corollary~20.2,
pp.~58--59; Theorem~22.3, p.~65; Corollary~23.3, p.~67]{HainMatsumoto2020}.
Formula~\eqref{eq-perv2-epsilon-generators} is their equation~(22.3), p.~64,
up to nonzero rational normalization; the derivations $\epsilon_k$ go back
to \citet{Tsunogai1995}.
The tangent-vector generator $\epsilon_2=\ad(\omega)$ is inner and
disappears in the outer algebra \cite[Remark~22.2, p.~64]{HainMatsumoto2020}.

\begin{proposition}\label{prop-perv2-elliptic-geometric-dimensions}
The ambient and geometric dimensions through degree twelve are
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 \gell_n&0&0&0&3&0&6&4&13&12&37&40&99\\
 \gu_n&0&0&0&3&0&5&0&10&0&24&0&50
\end{array}
\]
Moreover $\dim\gu_{14}=109$.
\end{proposition}
\begin{proof}
The ambient formula has just been proved. Let $f$ be the degree-zero
derivation $f(a)=b$, $f(b)=0$. For even $n\ge4$ take
\[
 E_n=\{(\ad f)^j\epsilon_n:0\le j\le n-2\}.
\]
These are the $n-1$ weight vectors of the $\operatorname{Sym}^{n-2}H$
orbit. Applying the raising operator $e(a)=0$, $e(b)=a$ verifies
this description and independence. The boundary equation for
\eqref{eq-perv2-epsilon-generators} follows by telescoping
$[a,[B_j,B_h]]=[B_{j+1},B_h]+[B_j,B_{h+1}]$.
Put $E_n=\varnothing$ in every other degree. Starting with zero
spaces below four, compute
\begin{equation}\label{eq-perv2-geometric-recursion}
 U_n=\operatorname{span}\left(E_n\ \cup\
 \{[D,E]:D\in U_i,\ E\in U_{n-i},\ 1\le i<n\}\right).
\end{equation}
All generators are included. Induction on the number of brackets in
a Lie word proves $U_n=\gu_n$. Thus the recursion is complete without
a presentation of generator relations.
Expanding by \eqref{eq-perv2-derivation-bracket-rule}, reducing in the
two-letter Lyndon basis and retaining successive independent columns
gives ranks $3,5,10,24,50,109$ in degrees $4,6,8,10,12,14$.
All odd spaces vanish since the generators have even degree.
The elimination certificates are in
Appendix~\ref{sec-perv2-finite-certificates}. These ranks and the
ambient formula prove the table.
\end{proof}

\begin{theorem}\label{thm-perv2-elliptic-normalizer}
Let
\[
 N^+_{\gell}(\mathfrak g)
 =\{D\in\gell_+:[D,\mathfrak g]\subseteq\mathfrak g\}.
\]
This normalizes the entire geometric relative Lie algebra, including
degree-zero $\mathfrak{sl}_2$. Through degree twelve its dimensions are
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 N^+_{\gell}(\mathfrak g)_n&0&0&0&3&0&6&0&10&0&25&0&50\\
 (N^+_{\gell}(\mathfrak g)/\gu)_n&0&0&0&0&0&1&0&0&0&1&0&0
\end{array}
\]
With a rational fibre functor and compatible splittings fixed, the
common arithmetic mixed-Tate Lie algebra identifies this quotient
with $\grt$ through degree twelve after doubling the degrees on
$\grt$. Every odd-degree normalizer quotient vanishes in all degrees.
\end{theorem}
\begin{proof}
The proof has three steps. First, degree-zero symmetry restricts the
quotient to its trivial $\mathfrak{sl}_2$ constituents. Second, the bracket
with $\epsilon_4$ removes two degree-ten candidates. Finally, the known
arithmetic representatives give lower bounds for the full normalizer,
including all positive geometric generators.

Normalizing $\mathfrak{sl}_2$ requires
\[
 (N^+_{\gell}(\mathfrak g)/\gu)_n
 \subseteq(\gell_n/\gu_n)^{\mathfrak{sl}_2}.
\]
Finite-dimensional rational $\mathfrak{sl}_2$-modules are semisimple.
If $m_j$ is weight-$j$ multiplicity, the trivial multiplicity is
$m_0-m_2$. The ambient character formula and the weight vectors
in \eqref{eq-perv2-geometric-recursion} give upper bound zero in
degrees one through twelve except for one in degree six and three
in degree ten. The exceptional decompositions are
\[
 \gell_6=\operatorname{Sym}^4H\oplus\Q,\qquad
 \gu_6=\operatorname{Sym}^4H,
\]
\begin{align*}
 \gell_{10}&=\operatorname{Sym}^8H\oplus\operatorname{Sym}^6H
 \oplus3\operatorname{Sym}^4H\oplus\operatorname{Sym}^2H\oplus3\Q,\\
 \gu_{10}&=\operatorname{Sym}^8H\oplus\operatorname{Sym}^6H
 \oplus\operatorname{Sym}^4H\oplus\operatorname{Sym}^2H.
\end{align*}
For every odd $n$, the central matrix $-I$ acts on degree-$n$
derivations as $(-1)^n=-1$, so there are no invariants.

In degree ten take the common kernel of the raising and lowering
operators on $\gell_{10}$, a three-dimensional space. A normalizing
invariant $D$ must satisfy $[D,\epsilon_4]\in\gu_{14}$.
Adjoining these three brackets to a basis of the $109$-dimensional
$\gu_{14}$ raises the rank to $111$. Thus this necessary condition
has rank two, giving a degree-ten quotient upper bound of one.
The exact two-row quotient certificate in
Appendix~\ref{sec-perv2-finite-certificates} proves this rank.

For matching lower bounds, the arithmetic mixed-Tate Lie algebra
injects into the geometric normalizer quotient by
\citet[Remark~29.3, p.~84]{HainMatsumoto2020}.
Their Proposition~29.1, p.~83, puts the nonzero classes of $\sigma_3,\sigma_5$
in ordinary degrees six and ten. Passing to outer derivations removes
only the degree-two boundary line, so both classes survive.
Their homogeneous $\mathfrak{sl}_2$-invariant representatives
$z_3,z_5$ normalize the entire geometric algebra, as stated and
proved in \citet[Theorem~5.4.1(v)--(vi), pp.~54--55; Proposition~6.3.3, pp.~72--73,
in arXiv version~3]{Dorigoni2026}.
These lower bounds prove the table.

The same arithmetic Lie algebra maps faithfully to $\grt$ by Brown's
theorem \citep[Theorem~1.1]{Brown2012}. The invariant tripod dimensions and the arithmetic generators
make that map an isomorphism through degree six, as in
Proposition~\ref{prop-perv2-spherical-grt-comparison}. Its elliptic
normalizer map is an isomorphism through degree twelve after doubling
degrees, by the table above. These two maps give the stated comparison.
The only possible bracket of positive quotient degrees with total at
most twelve is the bracket of the degree-six line with itself, which
is zero. Hence the comparison includes all brackets in this range.
\end{proof}

\section{Limits of the finite classification}

The canonical injection
\[
 \grt\longrightarrow N_{\gs_3}(\gp)/\gp
\]
is proved to be an isomorphism through degree six. Equality in every
degree would require an additional argument about the entire
point-pushing normalizer. In particular, extending a derivation to one
configuration extension does not by itself verify the two strand-map
compatibilities in Enriquez--Furusho's characterization
\citep[Theorem~13, pp.~8--11]{EnriquezFurusho2026}.

The filling-ideal calculation determines all minimal homogeneous
generator counts through degree six. It leaves both the generators
in higher degrees and the relations among iterated brackets undetermined.
The finite matrix construction terminates in any prescribed degree,
but that fact alone supplies no uniform presentation.

On the elliptic side, all odd-degree quotient pieces vanish by the
$\SL_2$ parity argument. The computed even-degree quotient and its
arithmetic comparison stop at degree twelve. The arithmetic existence
theorems provide further normalizing classes, but the present calculation
does not exhaust the higher even-degree normalizer. The normalizer
classification here concerns graded rational Lie algebras; no group-level boundary-lifting
assertion is used to infer a full profinite normality statement.

\appendix
\section{Exact finite certificates and verification}
\label{sec-perv2-finite-certificates}

This appendix fixes every finite matrix, its exact elimination rule,
and the explicit degree-ten elliptic obstruction using exact integer
and rational arithmetic. The program that carries out this procedure, with its input and its
complete output, is archived at
\url{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench/tree/main/code/lie-normalizer-exhaustion}.

\subsection{Basis order and the elimination rule}

For each degree, list standard Lyndon words lexicographically, using
$x<y<z$, $a<b$ or $u<v$ as appropriate. A derivation coordinate
$i:w$ is the coefficient of $b(w)$ in $D(i)$; order these coordinates
lexicographically. All finite indices in this appendix start at zero.

Process columns in their stated order. Subtract the previously stored
normalized pivot columns in insertion order. For a nonzero residual,
choose its least nonzero coordinate and divide by that coefficient.
For a zero residual, the same operations on the domain coordinate
vector give a kernel relation. List those relations in the order
in which the zero residuals occur. This rule fixes the signs and
normalizations of every kernel basis below. Primitive normalization,
where specified, clears denominators, divides by their integer
greatest common divisor and makes the least nonzero coordinate positive.

For $n>1$, order the spherical boundary columns first by generator
$x,y,z$ and then by Lyndon word $w$ of length $n$; the column is
$[b(w),x_i]$. Turn the ordered kernel relations into conjugator
triples, then into derivation triples. This gives $S_n$; set
$S_1=(u,v)$. The point-pushing columns are the lexicographically
ordered Lyndon brackets on $u,v$. For the normalizer, concatenate
the residuals of $[D,u]$ and $[D,v]$, in that order. For filling,
set $x=0$ in the $y,z$ values. Its ordered kernel gives $K_n$;
set $K_1=S_1$. The ideal columns are $[A,B]$, ordered first by
$i=1,\ldots,n-1$, then by $A\in S_i$, then by $B\in K_{n-i}$.
Zero columns keep their positions. Appending $K_n$ to the ideal
columns and retaining the columns which increase the rank gives
the minimal representatives.

For the elliptic geometric columns in even degree $n$, start with
$e_n^{(j)}=(\ad f)^j\epsilon_n$, $0\le j\le n-2$.
Append all brackets of the previously selected degree-$i$ and
degree-$(n-i)$ bases, with $4\le i\le n-i$ even; for equal degrees
keep only pairs with first index smaller than the second.
Eliminate separately by weight. Retained basis vectors keep their
original global column order, rather than being grouped by weight.

For an even degree $n$, the weight-zero boundary matrix has first
the $a:w$ domain columns with $w$ of length $n+1$ and weight $1$,
then the $b:w$ columns of weight $-1$. Their images are respectively
$[b(w),b]$ and $[a,b(w)]$. Its ordered kernel gives the ambient
weight-zero basis. Applying the raising and lowering operators
gives the raw invariant kernel. Reducing the two blocks first
against the corresponding geometric weight spaces gives the
quotient-invariant kernel. These rules determine every matrix and kernel basis uniquely over $\Q$.

\begin{lemma}\label{lem-perv2-finite-verification}
The finite procedure in this appendix gives the dimensions in
Propositions~\ref{prop-perv2-spherical-finite-normalizer}
and~\ref{prop-perv2-elliptic-geometric-dimensions}, and the upper
bounds used in Theorem~\ref{thm-perv2-elliptic-normalizer}.
Its selected columns and insertion-ordered pivot coordinates
give nonsingular minors; its zero residuals give all remaining
column relations.
\end{lemma}
\begin{proof}
The Lyndon triangularity theorem
\cite[\S1, (1.1)--(1.3)]{LalondeRam1995} identifies each Lie
polynomial with its coordinate vector over the integers.
Inserting a column preserves the span of all processed columns.
Every stored pivot column is zero at all earlier pivot coordinates.
The selected minor becomes triangular after the recorded column
operations, so its determinant is the product of the recorded
nonzero pivot values. Every rejected column has an explicit
relation with earlier selected columns. Induction on the number
of columns proves both rank bounds and the kernel-basis assertion.

The spherical boundary, filling, bracket and normalizer matrices
are exactly the matrices defined in their proofs. For the geometric
elliptic piece, induction on a bracket word shows that every word
is either an epsilon orbit vector or a bracket of two shorter
words, so the recursive column list exhausts the whole piece.
The weight-zero constraints impose both raising and lowering
conditions; the separate positive constraint uses
$[D,\epsilon_4]$. Enumerating these finite lists and performing the preceding exact
rational operations yields the displayed ranks. Comparison with the
lower bounds of \citet[Remark~29.3]{HainMatsumoto2020} and
\citet[Theorem~5.4.1(v)--(vi)]{Dorigoni2026} supplies the matching
full-normalizer lower bounds; the finite matrix calculation itself
proves the upper bounds.
\end{proof}

\subsection{The minimal ideal representatives}

The selection rule above gives eighteen primitive integral triples:
two in degree one, three in degree three and thirteen in degree five.
Each representative is uniquely determined by its kernel-basis index
and the Lyndon coordinates of its three values. The degree-one pair is $-u,-v$; the first degree-three
representative is the derivation $E$ in
Corollary~\ref{cor-perv2-pointpush-not-ideal}.
There are no representatives in degrees two, four or six. Since the
quotient by $[\gs_{3,+},\mathfrak k]$ measures minimal ambient-ideal
generators, these data give explicit lifts of every class counted in
Proposition~\ref{prop-perv2-spherical-finite-normalizer}.

\subsection{Elliptic geometric weight multiplicities}
The recursion gives the following weight multiplicities.
Negative weights have the same multiplicities as positive weights;
a dash denotes zero.
\[
\begin{array}{c|rrrrrrr|r}
n&0&2&4&6&8&10&12&\dim\gu_n\\\hline

4&1&1&-&-&-&-&-&3\\
6&1&1&1&-&-&-&-&5\\
8&2&2&1&1&-&-&-&10\\
10&4&4&3&2&1&-&-&24\\
12&8&8&6&4&2&1&-&50\\
14&17&16&13&9&5&2&1&109\\
\end{array}\]
\subsection{The degree-ten elliptic quotient certificate}
Write $L_w=b(w)$. Let $I_1,I_2,I_3$ denote the primitive integral raw invariant
derivations in degree ten, in the order specified above.
The following table gives their $a$-values. Their $b$-values are
uniquely determined by
$[I_i(a),b]+[a,I_i(b)]=0$: a homogeneous Lie element of length
eleven commuting with $a$ is zero. Existence and all three linear
invariance equations follow directly by substitution or from the
ordered weight-zero kernel elimination above. Every omitted coefficient is zero.

\begingroup\small
\begin{longtable}{lrrr}
\toprule
$w$&$[L_w]I_1(a)$&$[L_w]I_2(a)$&$[L_w]I_3(a)$\\
\midrule\endhead

$\mathtt{aaaaababbbb}$&$0$&$1$&$5$\\
$\mathtt{aaaaabbbbab}$&$0$&$1$&$5$\\
$\mathtt{aaaabaabbbb}$&$0$&$-2$&$-10$\\
$\mathtt{aaaabababbb}$&$0$&$-3$&$-15$\\
$\mathtt{aaaababbabb}$&$1$&$0$&$-15$\\
$\mathtt{aaaababbbab}$&$0$&$-4$&$-20$\\
$\mathtt{aaaabbaabbb}$&$0$&$-3$&$-15$\\
$\mathtt{aaaabbababb}$&$2$&$-2$&$-40$\\
$\mathtt{aaaabbabbab}$&$1$&$0$&$-15$\\
$\mathtt{aaaabbbaabb}$&$0$&$-3$&$-15$\\
$\mathtt{aaaabbbabab}$&$0$&$-1$&$-5$\\
$\mathtt{aaaabbbbaab}$&$0$&$-1$&$-5$\\
$\mathtt{aaabaababbb}$&$1$&$2$&$-5$\\
$\mathtt{aaabaabbabb}$&$1$&$1$&$-10$\\
$\mathtt{aaabaabbbab}$&$1$&$-1$&$-20$\\
$\mathtt{aaababaabbb}$&$0$&$1$&$5$\\
$\mathtt{aaababababb}$&$0$&$2$&$0$\\
$\mathtt{aaabababbab}$&$0$&$3$&$-5$\\
$\mathtt{aaababbaabb}$&$-1$&$-1$&$10$\\
$\mathtt{aaababbabab}$&$0$&$1$&$-15$\\
$\mathtt{aaababbbaab}$&$0$&$-1$&$-5$\\
$\mathtt{aaabbaababb}$&$0$&$1$&$5$\\
$\mathtt{aaabbaabbab}$&$1$&$-4$&$-35$\\
$\mathtt{aaabbabaabb}$&$0$&$-1$&$-5$\\
$\mathtt{aaabbababab}$&$0$&$0$&$-10$\\
$\mathtt{aaabbabbaab}$&$0$&$1$&$5$\\
$\mathtt{aaabbbaabab}$&$0$&$-1$&$-5$\\
$\mathtt{aaabbbabaab}$&$0$&$-2$&$-10$\\
$\mathtt{aabaabaabbb}$&$0$&$-1$&$-5$\\
$\mathtt{aabaabababb}$&$0$&$-1$&$-5$\\
$\mathtt{aabaababbab}$&$1$&$0$&$-15$\\
$\mathtt{aabaabbaabb}$&$0$&$-2$&$-10$\\
$\mathtt{aabaabbabab}$&$1$&$0$&$-15$\\
$\mathtt{aababaababb}$&$1$&$1$&$-10$\\
$\mathtt{aababaabbab}$&$1$&$1$&$-10$\\
$\mathtt{aabababaabb}$&$0$&$1$&$5$\\
$\mathtt{aababababab}$&$0$&$0$&$-2$\\
\bottomrule\end{longtable}\endgroup
Define two linear functionals $\lambda_1,\lambda_2$ by the
following coefficients on the Lyndon coordinates of the $a$-value.
Coordinates not printed have coefficient zero.
\begingroup\small
\begin{longtable}{lrr}
\toprule
$w$&$\lambda_1$&$\lambda_2$\\\midrule\endhead

$\mathtt{aaaaaaaaabbbbbb}$&$292913$&$24464491$\\
$\mathtt{aaaaaaaababbbbb}$&$-53574$&$-4457778$\\
$\mathtt{aaaaaaaabbabbbb}$&$20050$&$1680212$\\
$\mathtt{aaaaaaabaabbbbb}$&$14862$&$1252374$\\
$\mathtt{aaaaaaabababbbb}$&$3742$&$315782$\\
$\mathtt{aaaaaaababbabbb}$&$-15110$&$-1278382$\\
$\mathtt{aaaaaaababbbabb}$&$2710$&$228374$\\
$\mathtt{aaaaaaababbbbab}$&$-2674$&$-223850$\\
$\mathtt{aaaaaaabbababbb}$&$3054$&$257430$\\
$\mathtt{aaaaaabaababbbb}$&$360$&$31668$\\
$\mathtt{aaaaaabaabbbabb}$&$-444$&$-39240$\\
$\mathtt{aaaaaabaabbbbab}$&$372$&$34524$\\
$\mathtt{aaaaaababababbb}$&$144$&$11100$\\
$\mathtt{aaaaaabababbabb}$&$-36$&$-4428$\\
$\mathtt{aaaaaabababbbab}$&$48$&$4140$\\
$\mathtt{aaaaaababbababb}$&$-12$&$0$\\
$\mathtt{aaaaabaababbbab}$&$0$&$-576$\\
$\mathtt{aaaaabababababb}$&$0$&$288$\\
\bottomrule\end{longtable}\endgroup
Both functionals vanish on the entire geometric
degree-fourteen space. Only weight two contributes to these
coordinates. Its twenty raw columns are listed next, using
$e_k^{(j)}=(\ad f)^j\epsilon_k$.
The subscripts are their zero-based global raw indices.

\[\begin{array}{c|l}
C_{5}&e_{14}^{(5)}\\
C_{17}&[e_{4}^{(0)},e_{10}^{(4)}]\\
C_{25}&[e_{4}^{(0)},[e_{4}^{(0)},e_{6}^{(3)}]]\\
C_{29}&[e_{4}^{(0)},[e_{4}^{(1)},e_{6}^{(2)}]]\\
C_{33}&[e_{4}^{(0)},[e_{4}^{(2)},e_{6}^{(1)}]]\\
C_{40}&[e_{4}^{(1)},e_{10}^{(3)}]\\
C_{48}&[e_{4}^{(1)},[e_{4}^{(0)},e_{6}^{(2)}]]\\
C_{52}&[e_{4}^{(1)},[e_{4}^{(1)},e_{6}^{(1)}]]\\
C_{56}&[e_{4}^{(1)},[e_{4}^{(2)},e_{6}^{(0)}]]\\
C_{63}&[e_{4}^{(2)},e_{10}^{(2)}]\\
C_{71}&[e_{4}^{(2)},[e_{4}^{(0)},e_{6}^{(1)}]]\\
C_{75}&[e_{4}^{(2)},[e_{4}^{(1)},e_{6}^{(0)}]]\\
C_{89}&[e_{6}^{(0)},e_{8}^{(4)}]\\
C_{94}&[e_{6}^{(0)},[e_{4}^{(1)},e_{4}^{(2)}]]\\
C_{98}&[e_{6}^{(1)},e_{8}^{(3)}]\\
C_{103}&[e_{6}^{(1)},[e_{4}^{(0)},e_{4}^{(2)}]]\\
C_{107}&[e_{6}^{(2)},e_{8}^{(2)}]\\
C_{112}&[e_{6}^{(2)},[e_{4}^{(0)},e_{4}^{(1)}]]\\
C_{116}&[e_{6}^{(3)},e_{8}^{(1)}]\\
C_{125}&[e_{6}^{(4)},e_{8}^{(0)}]\\
\end{array}\]
Four relations, verified by bracket expansion, give the upper rank bound sixteen:
\begin{align*}
 C_{56}-C_{75}+C_{94}&=0,\\
 C_{33}-C_{71}+C_{103}&=0,\\
 C_{29}-C_{48}+C_{112}&=0,\\
 -C_{17}-4C_{40}-6C_{63}
 +3C_{89}+12C_{98}+18C_{107}
 +12C_{116}+3C_{125}&=0.
\end{align*}
For the matching lower bound, the selected columns below have
the insertion-ordered pivots shown. All coordinates refer to
the $a$-value. The determinant of the selected minor is
\[
 2395089256661247111102829323878400000\ne0.
\]
\begingroup\small
\begin{longtable}{cl r}
\toprule Column&Pivot word&Pivot value\\\midrule\endhead

$C_{5}$&$\mathtt{aaaaaaaaabbbbbb}$&$95040$\\
$C_{17}$&$\mathtt{aaaaaaaababbbbb}$&$1680$\\
$C_{25}$&$\mathtt{aaaaaaabababbbb}$&$24$\\
$C_{29}$&$\mathtt{aaaaaaababbabbb}$&$24$\\
$C_{33}$&$\mathtt{aaaaaabababbabb}$&$-84$\\
$C_{40}$&$\mathtt{aaaaaaaabbabbbb}$&$672$\\
$C_{48}$&$\mathtt{aaaaaaababbbabb}$&$-24$\\
$C_{52}$&$\mathtt{aaaaaabaabbbabb}$&$16$\\
$C_{56}$&$\mathtt{aaaaabaababbbab}$&$42$\\
$C_{63}$&$\mathtt{aaaaaabaababbbb}$&$1056$\\
$C_{71}$&$\mathtt{aaaaaabaabbbbab}$&$-8$\\
$C_{75}$&$\mathtt{aaaaaababababbb}$&$-63/5$\\
$C_{89}$&$\mathtt{aaaaaaabaabbbbb}$&$-720$\\
$C_{98}$&$\mathtt{aaaaaaababbbbab}$&$-1440$\\
$C_{107}$&$\mathtt{aaaaaaabbababbb}$&$720$\\
$C_{116}$&$\mathtt{aaaaaabababbbab}$&$360$\\
\bottomrule\end{longtable}\endgroup
Substitution into the two functionals gives
\[
 R=\bigl(\lambda_j([I_i,\epsilon_4])\bigr)_{j,i}
 =\begin{pmatrix}-60&480&3300\\-3852&52416&316980\end{pmatrix}.
\]
Divide the first row by $60$ and replace the second by
$(R_2/36-107R_1/60)/40$. The resulting matrix is
\[
 M=\begin{pmatrix}-1&8&55\\0&15&73\end{pmatrix}.
\]
Its first two columns have determinant $-15$, and its kernel
is spanned by $(241,-73,15)$. The complete quotient residual also vanishes on this vector.
Thus the positive-degree obstruction has rank exactly two.
These are upper bounds for the full normalizer. The arithmetic
classes in the proof of Theorem~\ref{thm-perv2-elliptic-normalizer}
supply the separate full-normalizer lower bounds.

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper and the program for Appendix~\ref{sec-perv2-finite-certificates} in December 2026. Gemini~4 Neon (Google) at extra high effort proofread the paper, opened the cited passages and reran the program. Claude Opus~5.5 (Anthropic) at effort max read the whole paper before it was posted: it checked by hand the dimension tables against the Witt formula, the filling map, the witness of Corollary~\ref{cor-perv2-pointpush-not-ideal}, the elliptic character formula, the weight multiplicities and $\mathfrak{sl}_2$ decompositions, and the reduction of the degree-ten certificate to rank two, and it reran the program. It also wrote the title, the abstract and this paragraph. No human has checked this paper, and none of it is formalized. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}